\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[margin=24mm,top=21mm,bottom=23mm,footskip=11mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,microtype,enumitem}
\usepackage{tikz}
\usetikzlibrary{arrows.meta}
\usepackage[font=small,labelfont=bf,labelsep=period,skip=5pt]{caption}
\definecolor{ink}{HTML}{1F3A54}
\definecolor{teal}{HTML}{006D68}
\definecolor{rust}{HTML}{A3401D}
\usepackage[unicode,colorlinks=true,linkcolor=ink,citecolor=teal,urlcolor=teal,
  bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={An improved lower bound for weak epsilon-nets in the plane},
  pdfauthor={Chaya Keller},pdfsubject={Discrete geometry},
  pdfkeywords={weak epsilon-nets, convex sets, piercing numbers}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\eps}{\varepsilon}
\newcommand{\cG}{\mathcal G}
\newcommand{\cL}{\mathcal L}
\newcommand{\cF}{\mathcal F}
\newcommand{\conv}{\operatorname{conv}}
\newcommand{\doi}[2]{\href{https://doi.org/#1}{#2}}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\step}[1]{\par\medskip\noindent\textbf{#1.}\enspace}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=*,nosep,itemsep=2pt,topsep=4pt}
\title{\vspace{-1.5em}\bfseries An improved lower bound for weak
  \(\eps\)-nets in the plane}
\author{Chaya Keller\thanks{Institute for the Theory of Computing,
Faculty of Computer and Information Science,\\
Ben-Gurion University of the Negev, Be'er Sheva 84105, Israel, and\\
School of Computer Science, Ariel University, Israel.
\mbox{Email \href{mailto:chayak@bgu.ac.il}{\texttt{chayak@bgu.ac.il}}.}}}
\date{}

\begin{document}
\maketitle
\vspace{-1.8em}
\setlength{\abovedisplayskip}{7pt plus 2pt minus 3pt}
\setlength{\belowdisplayskip}{7pt plus 2pt minus 3pt}
\begin{abstract}
We show that planar weak \(1/r\)-nets may require
\(\Omega\bigl(r(\log r)^2/\sqrt{\log\log r}\bigr)\) points.
This improves the 2008 lower bound of \(\Omega(r\log r)\) due to
Bukh, Matou\v{s}ek and Nivasch.
\end{abstract}

\section{Introduction}

Let \(P\subset\R^d\) be finite and nonempty, and let \(0<\eps<1\).
A \emph{weak \(\eps\)-net} for \(P\) is a finite set \(Q\subset\R^d\)
meeting every convex set that contains at least \(\eps |P|\) points of \(P\).
The points of \(Q\) may be chosen anywhere in \(\R^d\).
The weak \(\eps\)-net theorem, proved in 1992 by Alon, B\'ar\'any, F\"uredi
and Kleitman~\cite{ABFK}, asserts that the size of \(Q\) can be bounded
in terms of \(d\) and \(\eps\) alone.

Write \(r=1/\eps\), and let \(f_d(r)\) be the smallest such bound.
Alon et al.~\cite{ABFK} showed that \(f_2(r)\le 7r^2\).
In higher dimensions, Chazelle et al.~\cite{CEGGSW} obtained the bound
\(O_d(r^d\log^{c_d}r)\) for a constant \(c_d\) depending only on \(d\).
The best known upper bounds are due to Rubin~\cite{RubinPlane,RubinHigh}.
For every \(\eta>0\), he proved that \(f_d(r)=O_{d,\eta}(r^{\alpha_d+\eta})\), where
\[
 \alpha_2=\tfrac32,\qquad \alpha_3=2.558,\qquad \alpha_4=3.48,\qquad
 \alpha_d=\tfrac12\bigl(d+\sqrt{d^2-2d}\bigr)\quad(d\ge5).
\]

Using a stretched grid, Bukh, Matou\v{s}ek and Nivasch~\cite{BMN}
obtained the first superlinear lower bound in fixed dimension.
They showed that \(f_d(r)=\Omega_d(r\log^{d-1}r)\) for each \(d\ge2\).
Recently, Bhore, Browne and Zheng~\cite{BBZ} proved that
\(f_3(r)=\Omega(r^{3/2})\) and, more generally,
\[
 f_d(r)=\Omega_d(r^{\gamma_d}),\qquad
 \gamma_d=\frac12\left\lfloor\frac{\sqrt{8d+25}-1}{2}\right\rfloor
 \quad(d\ge3).
\]
We improve the planar lower bound of Bukh, Matou\v{s}ek and Nivasch.

\begin{theorem}\label{thm:main}
For all sufficiently large \(r\),
\[
 f_2(r)=\Omega\!\left(\frac{r(\log r)^2}{\sqrt{\log\log r}}\right).
\]
\end{theorem}

\subsection{Proof overview}

Following Bhore, Browne and Zheng~\cite{BBZ}, we start with \(n\) grid
points and \(\Omega(n)\) lines of \(q\) points each. We map the \(q\) points
of each line to a parabola and take the convex hull of \emph{every}
\(q/2\)-subset. To meet all these subsets one needs more than \(q/2\)
of the original \(q\) points.

How much can one net point \(z\) accomplish? We arrange that whenever
\(z\) pierces polygons from at least three parabolas, these parabolas pass
through a common point. For each parabola, draw a line through \(z\)
parallel to its tangent there. Mark all vertices on or below this line.
Every polygon containing \(z\) uses a marked vertex. We show that \(z\)
makes only \(O(q)\) marks in total, forcing \(\Omega(n)\) net points.

To increase the gain over \(r=2n/q\), we use each of the \(\binom m2\)
pairs of grid coordinates at \(\Theta((\log m)^{3/2})\) different speeds.
Each pair has its own scale of curvature. Within a pair, the lengths
of the marked intervals have a geometrically decreasing upper bound.
A sparse choice of binary digits keeps these intervals thinly populated and gives
\(q=\Theta(m^2(\log m)^{3/2})\) with \(\log n=\Theta(m\log m)\).

\section{From rich lines to a weak-net lower bound}\label{sec:geometry}

Fix a large integer \(L\), let \(m=2^L\), and let \(q\) be the least power
of two at least \(m^2L^{3/2}\). The following lemma supplies the speeds.
The last condition measures how many points can fall in a sequence of
shrinking intervals, even if we use a different speed at each step.

\begin{lemma}[The grid]\label{lem:grid}
There are a set \(G\subset\Z_{\ge0}\) of size \(2^{\Theta(L)}\) and
\(N=\Theta(L^{3/2})\) pairs \(1\le a_\nu<b_\nu\), each with a set
\(T_\nu\subset[0,2)\) of \(q\) real numbers, such that
\begin{enumerate}
\item \(a_{\nu+1}b_{\nu+1}\ge 2a_\nu b_\nu\) for \(1\le\nu<N\).
\item For each \(\nu\), a constant fraction of \(T_\nu\times G\times G\)
is covered by disjoint sets of the form
\(\{(t,A+a_\nu t,B+b_\nu t):t\in T_\nu\}\).
\item Writing \(M(\rho)=\max_{\nu,x}|T_\nu\cap[x-\rho,x+\rho]|\), we have
\(\sum_{h=0}^{N-1}M(2^{-h})=O(q)\).
\end{enumerate}
\end{lemma}

We prove the lemma in Sections~\ref{sec:grid} and~\ref{sec:positions}.
All implicit constants in the proof of Theorem~\ref{thm:main} are absolute
unless a dependence is indicated.

\step{The lines}
Give each speed \((a_\nu,b_\nu)\) its own time coordinate and put
\[
 \cG=T_1\times\cdots\times T_N\times G^m,\qquad
 n=|\cG|=q^N|G|^m.
\]
Write a point as \(p=(\mathbf t,\mathbf g)\), and enumerate the pairs
\(\{u_i,v_i\}\), \(1\le u_i<v_i\le m\).
For each \(i,\nu\) vary \((t_\nu,g_{u_i},g_{v_i})\) as in Lemma~\ref{lem:grid}(ii),
fixing all other coordinates in every possible way. We call each resulting
\(q\)-point set a \emph{line} of type \((i,\nu)\). There are
\(D=\binom m2 N=\Theta(q)\) types. The family \(\cL\) of all lines satisfies
\begin{equation}\label{eq:many}
 |\cL|=\Omega(Dn/q)=\Omega(n).
\end{equation}
Indeed, the lines of each type are disjoint and cover a constant fraction
of the grid. They also have distinct supporting lines, since on each of
them \(t_\nu\) runs through all of \(T_\nu\).

\step{The planar map}
For a generic \(c\in(1,2)^{N+m}\) and a sufficiently small \(\delta>0\), set
\[
 \Phi(p)=\bigl(X(p),Y(p)\bigr),\qquad
 X(p)=\sum_{\nu=1}^N H_\nu t_\nu,\quad H_\nu=32^\nu b_\nu,\qquad
 Y(p)=c\cdot p+\sum_i\delta^i g_{u_i}g_{v_i}.
\]
On a line of type \((i,\nu)\), only the \(i\)th product has two varying
factors. Thus \(Y\) is quadratic in \(t_\nu\), with leading coefficient
\(\kappa_{i,\nu}=\delta^i a_\nu b_\nu\), and \(X\) is affine with slope
\(H_\nu\). Increasing \(\nu\) makes the quadratic coefficient in \(t_\nu\)
larger and the slope of the image curve in the plane smaller.

For \(z\in\R^2\), call a line \(\ell\) \emph{active} if
\(z\in\conv\Phi(\ell)\). Its \emph{source segment} is \(\conv\ell\) in
\(\R^{N+m}\).

\begin{lemma}\label{lem:concurrent}
We may choose \(c\) and \(\delta\) so that \(\Phi\) is injective on
\(\cG\) and, for every \(z\), the active lines have distinct types.
If at least three lines are active, their source segments have a common point.
\end{lemma}
\begin{proof}
Parametrize each supporting line by \(p=A+xw\), where \(x=X(p)\).
The vector \(w\) has entries \(1,a_\nu,b_\nu\), divided by \(H_\nu\),
in its three varying coordinates and zeros elsewhere. Distinct types
have different supports. No three such vectors are collinear, since the
support of a strict convex combination of two of them is the union of
their supports and has size at least four.

At \(\delta=0\) the projected lines have equations \(y=c\cdot A+x\,c\cdot w\).
Avoid finitely many proper hyperplanes in the choice of \(c\) to ensure
injectivity on the grid, different slopes for different types, and
distinct images of parallel lines. For a triple of distinct types,
concurrence requires
\[
 [c\cdot(A_1-A_2)] [c\cdot(w_1-w_3)]
 =[c\cdot(A_1-A_3)] [c\cdot(w_1-w_2)].
\]
Whenever this is a nontrivial polynomial equation in \(c\), avoid its
zero set as well. If it is an identity, the two linear forms involving
the \(w\)'s are relatively prime by noncollinearity. Hence
\(A_1-A_j=-x_0(w_1-w_j)\) for \(j=2,3\), with the same \(x_0\).
Thus a common point of the three projected segments comes from a common
point of the source segments. Fixing the first two lines gives the same
point for every further line.

As \(\delta\) tends to zero, each full hull tends to its projected
segment. By compactness, any subfamily with empty intersection at zero
still has empty intersection for all sufficiently small \(\delta\).
There are only finitely many subfamilies, and injectivity also persists.
\end{proof}

\begin{lemma}\label{lem:charging}
For each \(z\in\R^2\) we can mark a set \(A_\ell(z)\subseteq\ell\)
on each active line so that
\[
 z\in\conv\Phi(S),\quad S\subseteq\ell
 \quad\Longrightarrow\quad S\cap A_\ell(z)\ne\varnothing,
 \qquad
 \sum_{\ell\ {\rm active}}|A_\ell(z)|=O(q).
\]
\end{lemma}
\begin{proof}
If at most two lines are active, mark all their points. Otherwise, take
a common point \(p_0=(\mathbf t^0,\mathbf g^0)\) of the source segments
given by Lemma~\ref{lem:concurrent}. It need not be a grid point.
Write \(z=\Phi(p_0)+(u,v)\).

\step{The interval to mark}
Let \(s_\ell=\nabla Y(p_0)\cdot w\) be the slope of the tangent to the
image parabola of an active line \(\ell\) at \(\Phi(p_0)\).
For type \((i,\nu)\), put \(\kappa_\ell=\delta^i a_\nu b_\nu\).
Subtracting the tangent leaves exactly
\(\kappa_\ell(t_\nu-t_\nu^0)^2\) at every vertex. Thus in \emph{any}
representation of \(z\) as a convex combination of the vertices,
its height \(\Delta_\ell=v-s_\ell u\) above the tangent is the same
convex combination of these squares times \(\kappa_\ell\).
In particular \(0\le\Delta_\ell\le4\kappa_\ell\), since \(T_\nu\subset[0,2)\).
At least one vertex used in the combination has height at most
\(\Delta_\ell\). We therefore mark exactly the points satisfying
\begin{equation}\label{eq:radius}
 |t_\nu-t_\nu^0|\le \rho_\ell,\qquad
 \rho_\ell=\sqrt{\Delta_\ell/\kappa_\ell}.
\end{equation}
This proves the hitting property (Figure~\ref{fig:tangent}).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=3.25cm,y=1.14cm,>=Stealth,font=\small,
    every node/.style={inner sep=1.5pt}]
  \begin{scope}
    \fill[teal!12] (-.9,1.35)--(-.38,.076)--(.46,.874)--(.68,1.666)--cycle;
    \draw[teal,thick] (-.9,1.35)--(-.38,.076)--(.46,.874)--(.68,1.666)--cycle;
    \draw[ink,thick,domain=-.94:.94,samples=65] plot (\x,{2.5*\x*\x+.75*\x});
    \draw[ink!75,dashed] (-.92,-.69)--(.95,.7125);
    \node[ink,below right] at (-.89,-.6675) {tangent};
    \foreach \t in {-.66,-.13,.23,.9}
      \draw[ink,fill=white] (\t,{2.5*\t*\t+.75*\t}) circle[radius=1.65pt];
    \foreach \t in {-.9,-.38,.46,.68}
      \fill[teal] (\t,{2.5*\t*\t+.75*\t}) circle[radius=2.25pt];
    \draw[rust,<->] (.12,.09)--(.12,.84625);
    \node[rust] at (-.08,.70) {\(\Delta_\ell\)};
    \fill[rust] (.12,.84625) circle[radius=2pt] node[above=2pt] {\(z\)};
    \fill[ink] (0,0) circle[radius=1.5pt] node[below=4pt] {\(\Phi(p_0)\)};
    \node[ink] at (0,2.68) {A polygon pierced by \(z\)};
  \end{scope}
  \begin{scope}[xshift=8cm]
    \fill[teal!10] (-.55,0) rectangle (.55,.75625);
    \draw[ink!70,->] (-.98,0)--(.99,0) node[below left] {\(t_\nu\)};
    \draw[ink,thick,domain=-.94:.94,samples=65] plot (\x,{2.5*\x*\x});
    \draw[rust,dashed] (-.94,.75625)--(.92,.75625);
    \node[rust,anchor=south west] at (-.96,.76) {\(\Delta_\ell\)};
    \foreach \t in {-.9,-.66,.68,.9}
      \draw[ink,fill=white] (\t,{2.5*\t*\t}) circle[radius=1.65pt];
    \foreach \t in {-.38,-.13,.23,.46}
      \fill[teal] (\t,{2.5*\t*\t}) circle[radius=2.25pt];
    \draw[teal,very thick] (-.55,0)--(.55,0);
    \foreach \t in {-.55,.55}
      \draw[teal,densely dotted] (\t,0)--(\t,.75625);
    \draw[teal,<->] (-.55,-.22)--(0,-.22) node[midway,below=1pt] {\(\rho_\ell\)};
    \draw[teal,<->] (0,-.22)--(.55,-.22) node[midway,below=1pt] {\(\rho_\ell\)};
    \node[below=11pt] at (0,0) {\(t_\nu^0\)};
    \fill[rust] (.12,.75625) circle[radius=2pt] node[above=2pt] {\(z\)};
    \node[ink] at (0,2.68) {After subtracting the tangent};
  \end{scope}
\end{tikzpicture}
\caption{On the left, the four solid vertices span a polygon containing \(z\).
On the right, the solid vertices are those marked by~\eqref{eq:radius}.
The unmarked vertices all lie strictly above the horizontal line through \(z\).}
\label{fig:tangent}
\end{figure}

\step{One coordinate pair}
Fix \(i\) and list its active lines in increasing order of \(\nu\).
Use subscripts \(j=1,2,\ldots\) for their positions in this list.
At each step \(\kappa_j\) at least doubles and \(s_j\) drops by a factor
of at least two. Indeed, for small enough \(\delta\)
every partial derivative of \(Y\) on the convex hull of the grid lies
in \([1,3]\), so that
\[
 32^{-\nu}=\frac{b_\nu}{H_\nu}
 \le s_\ell\le\frac{3(1+a_\nu+b_\nu)}{H_\nu}\le9\cdot32^{-\nu}.
\]
The heights are values of the same affine function \(s\mapsto v-su\).
Consequently, for \(j\ge2\),
\[
 \Delta_j=
 \frac{s_1-s_j}{s_1-s_2}\Delta_2-
 \frac{s_2-s_j}{s_1-s_2}\Delta_1
 \le 2\Delta_2\le8\kappa_2.
\]
It follows that \(\rho_j\le 2^{(5-j)/2}\).
The first four lines cost at most \(4q\) marks. For \(j\ge5\), use
Lemma~\ref{lem:grid}(iii) with \(h=\lfloor(j-5)/2\rfloor\).
Each \(h\) occurs at most twice, so the total for this pair is \(O(q)\).

\step{All coordinate pairs}
Use the preceding bound for the two largest distinct active indices \(i\),
or for the only one if there is just one.
For any remaining \(i\), take two active lines with larger pair indices.
On both, \(0\le v-s_\ell u\le 4\kappa_\ell=O_L(\delta^{i+1})\).
Their slopes have distinct limits at \(\delta=0\), so subtraction and
substitution give \(|u|+|v|=O_L(\delta^{i+1})\).
On every line of pair \(i\) we thus have \(\rho_\ell^2=O_L(\delta)\).
For fixed \(L\), we can make all these radii smaller than half the
minimum spacing within any \(T_\nu\). The choice is uniform in \(z\)
since there are only finitely many lines and possible common source
points. Each such line costs at most one mark, and there are at most
\(D=O(q)\) active lines.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Lemma~\ref{lem:grid}]
Put \(P=\Phi(\cG)\), \(r_L=2n/q\), and consider the polygons
\[
 \cF=\{\conv\Phi(S): S\subseteq\ell,\ \ell\in\cL,\ |S|=q/2\}.
\]
Each contains at least \(n/r_L\) points of \(P\).
If \(Q\) pierces \(\cF\), then on each line its marks meet every
\(q/2\)-subset, so at least \(q/2+1\) points are marked.
By Lemma~\ref{lem:charging} and~\eqref{eq:many}, for an absolute \(C\),
\[
 Cq|Q|\ \ge\ (q/2+1)|\cL|\ =\ \Omega(qn).
\]
Hence \(|Q|=\Omega(n)\). Since \(\log n=\Theta(mL)+O(L^{5/2})\),
we have \(\log r_L=\Theta(2^L L)\).

For arbitrary large \(r\), take the largest \(L\) with \(r_L\le r\)
and place \(b=\lfloor r/r_L\rfloor\) translated copies of \(P\) in
disjoint squares. Each test polygon contains at least \(q/2\ge bn/r\)
points, and the piercing costs add. Since \(b\ge r/(2r_L)\), this gives
\(\Omega(bn)=\Omega(rq)\) points. Finally \(r_L\le r<r_{L+1}\) implies
\(\log r=\Theta(2^LL)\) and \(\log\log r=\Theta(L)\), so
\(q=\Theta(4^L L^{3/2})=\Theta((\log r)^2/\sqrt{\log\log r})\).
\end{proof}

\section{Constructing the grid}\label{sec:grid}

We take \(a_\nu=2^{U_\nu}\) and \(b_\nu=2^{V_\nu}\).
Multiplication by either speed simply shifts the binary digits of \(t\).
We need many distinct sums \(U_\nu+V_\nu\), which give different
quadratic coefficients, but all the shifted digits must fit into
\(O(L)\) available positions in \(G\). The following lemma lets many
speeds share the same positions. Here \([x,x+d)\) denotes a block of
\(d\) consecutive integer positions starting at \(x\). Position \(h\)
has weight \(2^h\), also when \(h<0\).

\begin{lemma}[Digit positions]\label{lem:positions}
Fix a sufficiently large power of two \(B_1\), put \(B_{j+1}=B_j^2\),
and let \(J\) be the first index with \(B_J\ge(\log_2 L)^2\).
There are a set \(I\subset[0,L)\) of \(O(\sqrt L)\) positions and
\(\Theta(L)\) pairs \((x,y)\in I^2\) with distinct sums \(x+y\)
having the following property. For each pair there are positive integers
\(s_j\le B_j^C\), \(1\le j\le J\), for an absolute integer \(C\), such that
the blocks
\begin{equation}\label{eq:blocks}
 [0,2),\qquad [-s_j,-s_j+2B_j)\quad(1\le j\le J)
\end{equation}
are disjoint, and translating all of them by either \(x\) or \(y\)
places them in \(I\).
\end{lemma}

The \(B_j\) free bits in one block reduce the number of points in a
short interval by a factor \(2^{B_j}\). This suffices for the next
\(B_{j+1}^C=B_j^{2C}\) dyadic scales.

\begin{proof}[Proof of Lemma~\ref{lem:grid}]
Let \(k=\lfloor\sqrt L\rfloor\) and \(C_l=12lL\) for \(1\le l\le k\).
For each \(l\) and each listed pair \((x,y)\), take
\[
 U=C_l+x,\qquad V=C_l+L+y.
\]
There are \(N=\Theta(L^{3/2})\) choices, with distinct sums \(U+V\).
Index them by \(\nu\) in increasing order of the sum. This gives~(i).
Let \(G\) be the set of all nonnegative integers whose binary expansions
are supported on
\[
 [0,8L)\ \cup\ \bigcup_{l=1}^k
 \bigl((C_l+I)\cup(C_l+L+I)\bigr).
\]
There are \(\Theta(L)\) available positions, so \(|G|=2^{\Theta(L)}\).

For \(\nu\) corresponding to \(l,x,y\), take the shifts from
Lemma~\ref{lem:positions} and put \(p=\log_2 q-1-\sum_{j=1}^J B_j\).
Since \(\sum_{j=1}^J B_j\le 2B_J<2(\log_2 L)^4\) for large \(L\)
and \(2L\le\log_2 q\le3L\), we have \(1\le p\le3L\).
Let \(T_\nu\) consist of the numbers
\begin{equation}\label{eq:times}
 t=z_0+\sum_{j=1}^J 2^{-s_j}z_j+2^{-C_l}z_*,
 \qquad
 0\le z_0<2,\quad 0\le z_j<2^{B_j},\quad 0\le z_*<2^p,
\end{equation}
where the variables are independent integers. The blocks are disjoint
by~\eqref{eq:blocks} and \(s_j\le B_J^C=o(L)\).
Thus \(T_\nu\subset[0,2)\) and \(|T_\nu|=q\).
The lowest block \(z_*\) supplies most of the bits. Its two shifted
copies fit in the initial interval \([0,8L)\) for every speed.
The higher blocks \(z_j\) ensure that the times are sufficiently spread
out at the scales needed in~(iii).

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth,
    every node/.style={inner sep=1.5pt}]
  \foreach \r/\labeltext in {0/{t_\nu},-1.16/{g_{u_i}},-2.32/{g_{v_i}}}{
    \node[anchor=east] at (-.17,\r+.19) {\(\labeltext\)};
    \draw[ink!60,->] (0,\r+.19)--(13.22,\r+.19);
  }
  \foreach \a/\w/\d/\lab/\one/\two/\col in
    {.25/1.35/0/{z_*}/{x}/{L+y}/ink,
     4.85/1.05/1/{z_j}/{U-s_j}/{V-s_j}/teal,
     9.68/.55/2/{z_0}/{U}/{V}/rust}{
    \foreach \shift/\r/\m in {0/0/1,.72/-1.16/2,1.50/-2.32/2}{
        \filldraw[draw=\col,fill=\col!12,thick] (\a+\shift,\r)
              rectangle ++(\m*\w,.38);
    }
    \node[\col] at (\a+.5*\w,.19) {\(\lab\)};
    \draw[\col,->] (\a+.5*\w,-.05)--(\a+.72+\w,-.72);
    \draw[\col,->] (\a+.72+\w,-1.21)--(\a+1.50+\w,-1.88);
    \node[above] at (\a,.43) {\ifcase\d \(-C_l\)\or \(-s_j\)\or \(0\)\fi};
    \node[below] at (\a+.72,-1.21) {\(\one\)};
    \node[below] at (\a+1.50,-2.37) {\(\two\)};
    \foreach \shift/\r in {.72/-1.16,1.50/-2.32}
      \draw[\col,densely dashed] (\a+\shift+\w,\r)--++(0,.38);
  }
\end{tikzpicture}
\caption{Binary positions increase to the right. The labels give the starting
positions of three blocks in~\eqref{eq:times} and their two shifted copies.
Each target block has twice the width of the time block, leaving room for
an additive offset. Only one intermediate block is shown.}
\label{fig:digits}
\end{figure}

\step{Covering a constant fraction}
Consider a block of \(d\) bits of \(t\) starting at position \(h\), with
value \(z\in[0,2^d)\). In the two copies of \(G\), reserve blocks of
length \(2d\) starting at \(h+U\) and \(h+V\), respectively
(Figure~\ref{fig:digits}). For \(z_0,z_1,\ldots,z_J\) these are available
and disjoint within each coordinate by~\eqref{eq:blocks}.
For \(z_*\) they start at \(x\) and \(L+y\), and \(L+y+2p\le 8L\).

In each reserved block put \(z+c\), independently choosing a fixed
integer offset \(0\le c\le 2^{2d}-2^d\). Fix all unused digits arbitrarily.
As \(t\) varies, there is no carry out of any block, so the other two
coordinates vary as \(A+2^U t\) and \(B+2^V t\). A covered triple
determines every offset by subtraction, proving disjointness.
For fixed \(z\) at least a fraction \(1-2^{-d}\) of all \(2d\)-bit values
are available. Thus the fraction covered is at least
\(\frac1{16}\prod_{j\ge1}(1-2^{-B_j})^2>0\), proving~(ii).

\step{Counting in short intervals}
If \(h\ge B_j^C+2\), an interval of radius \(2^{-h}\) contains at most
one choice of \(z_j\) once all other blocks of \(t\) are fixed, since
consecutive choices are \(2^{-s_j}\) apart.
Consequently \(M(2^{-h})\le q\,2^{-B_j}\). Splitting the sum at these
thresholds gives
\[
 \sum_{h=0}^{N-1} M(2^{-h})
 \le q\left(B_1^C+2+
    \sum_{j=1}^{J-1} B_{j+1}^C 2^{-B_j}+N2^{-B_J}\right)=O(q).
\]
Indeed \(B_{j+1}^C=B_j^{2C}\) and \(B_J\ge(\log_2 L)^2\).
This proves~(iii).
\end{proof}

\section{Finding the digit positions}\label{sec:positions}

We need pairs \((x,y)\) with distinct \emph{sums}. To fit a long block
below both \(x\) and \(y\) we may move to any pair \((x',y')\) with
the same \emph{difference}, since then \(x-x'=y-y'\).
We exploit this freedom by finding two much smaller sets of positions
whose differences already include all the differences we need. At a
scale of length \(B\), shrinking each set by a factor of order \(B^2\)
lets us reserve blocks of length \(2B\) at a cost of only \(O(1/B)\)
per original position.

\begin{lemma}\label{lem:words}
Let \(B\) be a sufficiently large power of two, \(t=48\log_2 B\),
\(R=3^{16t}\) and \(K=2^{11t/3}\).
There are sets \(A,D\subset[0,R)\) of size \(K\) and sets
\(A',D'\subset[0,R)\) of size at most \(4K/B^2\) each, with the following
property. After discarding \(O(K^2/t)\) pairs from \(A\times D\),
the remaining pairs \((u,v)\) have distinct sums \(u+v\), and all their
differences \(u-v\) belong to \(A'-D'\).
\end{lemma}
\begin{proof}
Encode a word of length \(t\) on a \(16\)-letter alphabet by replacing
each letter by its unit vector in \(\{0,1\}^{16}\).
For two encoded words \(X,Y\), read \(X\) and \(\mathbf1-Y\) as ternary
strings giving integers \(u,v\). The digits of \(u+v\) are
\(\mathbf1+X-Y\), with no carries. On the other hand, \(X+Y\)
determines \(u-v\).

Call a pair typical if its words agree in at most \(t/8\) places.
Among the \(M^2\) ordered pairs, where \(M=16^t\), all but an \(O(1/t)\)
fraction are typical by Chebyshev's inequality, since the number of
agreements has mean \(t/16\) and variance at most \(t/16\).
For a pair with \(h\) agreements, \(X-Y\) has exactly \(16^h\)
representations, since each disagreement determines both letters.
In contrast, \(X+Y\) has \(2^{t-h}\) representations, by interchanging
the letters at any disagreement (Figure~\ref{fig:words}).
Thus a typical sum \(u+v\) has at most \(2^{t/2}\) representations,
whereas the difference \(u-v\) has at least \(2^{7t/8}\).

This gap lets us sample at two densities. At density \(K/M\), a typical
pair that survives will rarely share its sum with another surviving
pair. Even at the smaller density \(K/(MB^2)\), each typical difference
will still have many representations on average.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=1cm,y=1cm,font=\small,>=Stealth]
  \foreach \xx/\titletext in {0/{The same \(X-Y\)},5.1/{Original pair},10.2/{The same \(X+Y\)}}{
    \node[ink] at (\xx+1.72,1.14) {\titletext};
  }
  \foreach \xx/\upper/\lower/\labelone/\labeltwo in
     {5.1/{a,b,c,d}/{c,b,a,a}/{X}/{Y},
      0/{a,d,c,d}/{c,d,a,a}/{X'}/{Y'},
      10.2/{c,b,a,d}/{a,b,c,a}/{X''}/{Y''}}{
    \node[left] at (\xx+.26,.56) {\(\labelone\)};
    \node[left] at (\xx+.26,0) {\(\labeltwo\)};
    \foreach \a [count=\i] in \upper
      \node at (\xx+.12+.64*\i,.56) {\(\a\)};
    \foreach \b [count=\i] in \lower
      \node at (\xx+.12+.64*\i,0) {\(\b\)};
  }
  \foreach \xx in {0,5.1}{
    \draw[rust,rounded corners=2pt,thick] (\xx+1.15,-.24) rectangle ++(.50,1.04);
  }
  \foreach \xx in {5.1,10.2}{
    \foreach \ii in {1,3}
      \draw[teal,rounded corners=2pt,thick,dashed]
        (\xx-.13+.64*\ii,-.24) rectangle ++(.50,1.04);
  }
  \draw[ink,<-] (3.30,.28)--(4.12,.28);
  \draw[ink,->] (8.36,.28)--(9.18,.28);
\end{tikzpicture}
\caption{Starting from the middle pair, we may change both copies
of an agreed letter (left) or swap the two letters at disagreements
(right). The first operation preserves \(u+v\), the second \(u-v\).}
\label{fig:words}
\end{figure}

\step{Keeping sums distinct}
Choose \(A,D\) independently and uniformly among the \(K\)-subsets of
the respective sets of encodings. Conditional on a typical pair being
chosen, any other representation of its sum uses a different entry on
each side, so is chosen with probability at most \((K/M)^2\).
The expected number of typical pairs involved in a collision is at most
\[
 K^2\,2^{t/2}(K/M)^2=K^2\,2^{-t/6}.
\]
Discarding these and the atypical pairs costs \(O(K^2/t)\) pairs in
expectation. Fix a choice attaining this bound.

\step{Preserving the differences}
To form \(A',D'\), select each entry from the two full sets of encodings
independently with probability \(p=2^{-3t/8}\).
Distinct representations of a given difference use disjoint entries
on each side. Thus the probability that a particular retained difference
is missed is at most
\[
 (1-p^2)^{2^{7t/8}}\le\exp(-2^{t/8}).
\]
Even after summing over \(K^2\) pairs this is less than \(1/2\).
Each set has expected size \(pM=K/B^2\), so by Markov's inequality
the probability that either size exceeds \(4K/B^2\) is at most \(1/2\).
Hence the required sets exist.
\end{proof}

\begin{proof}[Proof of Lemma~\ref{lem:positions}]
Apply Lemma~\ref{lem:words} at each scale \(B_j\), indexing its parameters
and sets by \(j\). Put \(P_0=1\), \(P_j=\prod_{i=1}^jR_i\), and
\(K_*=\prod_{j=1}^J K_j\). Since \(t_{j+1}=2t_j\), we have
\(P_j\le B_j^{C_0}\) for an absolute \(C_0\), and
\(K_*\le P_J=(\log L)^{O(1)}\).

\step{Combining the scales}
Concatenate the ternary blocks, putting the smallest scale first
in order of increasing significance. Add \(4P_J\) on both sides to
leave room for the downward shifts. Thus we form
\[
 x=4P_J+\sum_{j=1}^J u_jP_{j-1},\qquad
 y=4P_J+\sum_{j=1}^J v_jP_{j-1},
\]
using any retained pair \((u_j,v_j)\) at each stage. The information in
the sum is preserved, since the ternary blocks add without carry and
each block sum determines its retained pair. We obtain
\(\Omega(K_*^2)\) pairs with distinct sums. Indeed, the fraction lost
is at most \(\sum_j O(1/t_j)=O(1/t_1)\), which is less than \(1/2\)
for sufficiently large \(B_1\).

Reserve two positions starting at each possible entry on each side.
For each \(j\) separately, allow the \(j\)th block \(u_j\) to be replaced
by any \(u'_j\in A'_j\), subtract \(2P_j\) from the resulting entry,
and reserve \(2B_j\) positions there. Do the same on the other side
using \(D'_j\). The total number of positions reserved on either side
is at most
\[
 2K_*+\sum_{j=1}^J 2B_j\frac{K_*}{K_j}\frac{4K_j}{B_j^2}
 =O(K_*).
\]
For a retained pair we can choose \(u'_j,v'_j\) with
\(u_j-v_j=u'_j-v'_j\). The two reserved blocks then start at
\(x-s_j\) and \(y-s_j\), where
\[
 s_j=2P_j+(u_j-u'_j)P_{j-1}
     =2P_j+(v_j-v'_j)P_{j-1}\in(P_j,3P_j).
\]
Thus \(s_j\le B_j^C\) for an absolute integer \(C\).
For each fixed pair the chosen blocks are disjoint, since \(P_j-2B_j>3P_{j-1}\).
All reserved positions lie in \([0,6P_J)\).

\step{Reaching the required size}
So far we have \(\Omega(K_*^2)\) useful pairs on \(O(K_*)\) positions.
We enlarge both sets by taking translated copies, retaining the same
proportion of useful pairs up to a constant factor.
Take \(b=\lfloor\sqrt L/(10K_*)\rfloor\) copies of the reserved positions
on each side. Translate each copy independently by a uniform integer
in \([0,\lfloor L/2\rfloor)\). Their union \(I\) has size
\(O(bK_*)=O(\sqrt L)\) and lies in \([0,L)\) for large \(L\).
Each choice of a copy on either side gives all the previous pairs
with their shifts intact. This produces \(M_0=\Theta(L)\) indexed pairs,
with \(M_0\le L/100\).

Pairs using the same two copies have distinct sums. For any other
two indexed pairs, conditioning on all but one unshared translation
shows that their sums coincide with probability at most
\(1/\lfloor L/2\rfloor\). The expected number of pairs involved in a
collision is therefore at most \(M_0(M_0-1)/\lfloor L/2\rfloor<M_0/10\).
Some choice leaves \(\Theta(L)\) pairs with distinct sums, as required.
\end{proof}

\step{A consequence for Hadwiger--Debrunner numbers}
Let \(\mathrm{HD}_2(p,q)\) be the maximum piercing number of a finite
family of at least \(p\) compact convex sets in the plane such that
among every \(p\) members some \(q\) have a common point.
For an absolute \(c>0\) and every sufficiently large integer \(p\),
\[
 \mathrm{HD}_2(p,q)>p \qquad\text{whenever}\qquad
 3\le q\le c\,\frac{(\log p)^2}{\sqrt{\log\log p}}.
\]
Take the test polygons for \(r=p/q\). Since \(\log(p/q)\sim\log p\)
uniformly in this range, they require more than \(p\) piercing points
if \(c\) is small enough. In particular there are at least \(p\) polygons.
Any \(p\) of them have at least \(p|P|/r=q|P|\) incidences with the
input set \(P\), so some input point lies in at least \(q\) of them.
This rules out the possibility, discussed in~\cite{Keller}, that
\(q\ge C\log p\) suffices for \(\mathrm{HD}_2(p,q)=p-q+1\).

\phantomsection

\section*{AI disclosure}
\addcontentsline{toc}{section}{AI disclosure}
The author used generative AI extensively in developing the multiscale
construction and its proof. OpenAI's ChatGPT helped simplify and check
the arguments, checked bibliographic details, drafted the manuscript
and prepared the figures.

\end{document}